\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Boundary regularity and full Kobayashi visibility in convex domains}}
\allowdisplaybreaks[2]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\A}{\mathcal A}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title{Boundary regularity and full Kobayashi visibility\\
in convex domains}
\author{Anwoy Maitra\\ Department of Mathematics\\ Indian Institute of Technology Madras\\
Chennai--600036, Tamil Nadu, India\\ \texttt{anwoy@iitm.ac.in}}

\begin{document}
\maketitle

\begin{abstract}
We prove that every bounded convex, $\C$-strictly convex domain with
$C^{1,\mathrm{Dini}}$ boundary has the full visibility property for the
Kobayashi distance. The proof proceeds by controlling finite changes of 
the complex
supporting-hyperplane data between points at bounded Kobayashi distance.
The point is that a
Dini summation argument can be applied to deal with
almost-geodesics with {\em arbitrary} fixed
multiplicative and additive constants.
\end{abstract}

\subsection*{Declaration on use of AI tools} Generative AI (specifically, 
OpenAI's GPT-6 Astra and Anthropic's Claude Opus 5.5, both commercially
available), were used in the preparation of this article. The main
theorem were obtained at the end of extensive human-AI interaction.
The text itself is
almost entirely AI-generated, with some human editing. The author takes
complete responsibility for the mathematical content.

\section{Statements, definitions and conventions}

The notion of visibility used below was introduced in \cite{BZ,Bharali_Maitra}.
It has subsequently been studied extensively in, e.g., \cite{BNT,CMS,BZUnb,Okten}.
Several sufficient conditions are available for (full) visibility; see, for
example, \cite[Theorem~1.4]{BZ}, \cite[Theorem~1.5]{Bharali_Maitra}, 
\cite[Theorem~1.3]{CMS}, \cite[Theorem~1.4]{BZUnb}. These results, while differing
in their technical hypotheses, are similar in spirit: they all posit (local)
control on the Kobayashi distance and the Kobayashi--Royden metric. Specifically,
they impose an upper bound on the distance and a growth condition (effectively
a lower bound) on the metric. In the case of bounded convex domains, the upper
bound is automatic, as stated, for example, in \cite{BZ} (see the proof of 
Corollary~2.4) and \cite{BZUnb} (see subsection~1.1). The growth condition on the
Kobayashi--Royden metric is what needs to be postulated, and it enters through
an integrability condition (see the results cited). The theorem below shows that,
under the (relatively mild) assumptions of $\C$-strict convexity and 
$C^{1,\mathrm{Dini}}$ boundary regularity, this growth condition can be dispensed
with.

We point out that the proof of the theorem below is, in spirit, similar to that
of Theorem~1.4 in \cite{BZ}; see \cite[Section~5]{BZ} or that of 
\cite[Theorem~11]{Okten}. The kernel of the idea of the proof goes back to
\cite[Theorem~2.11]{ZimCharDomLimAut}.

\begin{mainthm}\label{thm:A}
Let $\Omega\subset\C^n$ be a bounded convex domain with
$C^{1,\mathrm{Dini}}$ boundary. If $\Omega$ is $\C$-strictly convex,
then $\Omega$ has the full visibility property with respect to the
Kobayashi distance.
\end{mainthm}

We identify $\C^n$ with $\R^{2n}$ and use the Hermitian product
\[
 \ip zw=\sum_{\ell=1}^n z_\ell\overline{w_\ell},
\]
linear in the first variable. The real Euclidean scalar product is
$z\cdot w=\operatorname{Re}\ip zw$. Norms are Euclidean. Gradients and
differentials of real-valued functions are real derivatives. For an open
set $\Omega$ and $z\in\Omega$, write
\[
 \delta_\Omega(z)=\dist(z,\partial\Omega)=\dist(z,\Omega^c).
\]

Our normalization of the Kobayashi--Royden metric is
\[
 \kappa_\Omega(z;v)=
 \inf\left\{a>0:\ \exists f\in\mathcal O(\D,\Omega),\
 f(0)=z,\ f'(0)=v/a\right\}.
\]
Thus $\kappa_\D(0;v)=|v|$. We use the standard length characterization
of the Kobayashi distance:
\begin{equation}\label{eq:length}
 k_\Omega(z,w)=\inf_\gamma\ell_\Omega(\gamma),\qquad
 \ell_\Omega(\gamma)=\int\kappa_\Omega(\gamma(t);\gamma'(t))\,dt,
\end{equation}
where the infimum is over absolutely continuous curves $\gamma$
joining $z$ to
$w$. Holomorphic maps decrease both $k$ and $\kappa$. For the half-plane
$\mathbb H=\{\operatorname{Re}\zeta>0\}$, the elementary formulas are
\begin{equation}\label{eq:halfplane}
 \kappa_{\mathbb H}(\zeta;\xi)
 =\frac{|\xi|}{2\operatorname{Re}\zeta},\qquad
 k_{\mathbb H}(d,b)
 =\operatorname{arctanh}\left|\frac{b-d}{b+d}\right|
 \quad(d>0,\ b\in\mathbb H).
\end{equation}
These formulas, holomorphic contraction, and \eqref{eq:length} are the
basic facts about the Kobayashi metric used here. We prove the geometric
and quantitative estimates required for the theorem.

\begin{definition}[Almost-geodesics]\label{def:almost}
Let $\lambda\ge1$ and $\epsilon\ge0$. A
$(\lambda,\epsilon)$-\emph{almost-geodesic} is an absolutely continuous
curve $\sigma:[a,b]\to\Omega$ such that
\[
 \lambda^{-1}|t-s|-\epsilon
 \le k_\Omega(\sigma(s),\sigma(t))
 \le\lambda|t-s|+\epsilon
 \qquad(s,t\in[a,b]),
\]
and $\kappa_\Omega(\sigma(t);\sigma'(t))\le\lambda$ for almost every $t$.
\end{definition}

\begin{definition}[Visibility and weak visibility]\label{def:visibility}
A bounded domain has \emph{full visibility} if, for every $\lambda\ge1$,
$\epsilon\ge0$, and distinct $p,q\in\partial\Omega$, there exist
neighborhoods $U$ of $p$ and $V$ of $q$ with disjoint closures and a
compact set $K\subset\Omega$ such that every
$(\lambda,\epsilon)$-almost-geodesic with one endpoint in $U\cap\Omega$
and the other in $V\cap\Omega$ meets $K$.
\emph{Weak visibility} is the same condition restricted to $\lambda=1$
and all $\epsilon\ge0$.
\end{definition}

\begin{definition}[Real and $\C$-strict convexity]\label{def:strict}
A convex domain is \emph{real strictly convex} if the open segment joining
any two distinct points of its closure lies in the domain. It is
\emph{$\C$-strictly convex} if every affine complex line disjoint from
the domain contains at most one point of its boundary.
\end{definition}

Real strict convexity implies $\C$-strict convexity, because a complex
line containing two boundary points also contains their midpoint.
For a convex domain with $C^1$ boundary, let $N(p)$ be the outward unit
normal at $p$. Its affine complex tangent hyperplane is
\begin{equation}\label{eq:Hp}
 H_p=\{z\in\C^n:\ip{z-p}{N(p)}=0\}.
\end{equation}
In this setting, $\C$-strict convexity is equivalent to
\begin{equation}\label{eq:strict-face}
 H_p\cap\overline\Omega=\{p\}\qquad(p\in\partial\Omega).
\end{equation}
To prove the forward implication, observe that the real supporting
half-space inequality makes $H_p$ disjoint from $\Omega$. If
$q\in H_p\cap\overline\Omega$ and $q\ne p$, the complex line through $p,q$
lies in $H_p$ and contradicts Definition~\ref{def:strict}.
Conversely, suppose \eqref{eq:strict-face} holds and a complex line
$p+\C v$, with $p\in\partial\Omega$, is disjoint from $\Omega$.
If $\ip v{N(p)}\ne0$, choose $c\in\C$ with
$\operatorname{Re}(c\ip v{N(p)})<0$. A local $C^1$ defining function
then puts $p+tcv$ in $\Omega$ for small $t>0$, a contradiction.
Thus the line lies in $H_p$, and \eqref{eq:strict-face} permits no second
boundary point.

\begin{definition}[Dini modulus]\label{def:dini}
A nondecreasing function $\omega:[0,r_0]\to[0,\infty)$ is a
\emph{Dini modulus} if $\omega(0)=0$, $\omega(r)\to0$ as $r\downarrow0$,
and
\[
 \int_0^{r_0}\frac{\omega(r)}r\,dr<\infty.
\]
A domain has $C^{1,\mathrm{Dini}}$ boundary if it has local real graph
representations by $C^1$ functions whose first derivatives have Dini
moduli of continuity on smaller charts. The term $C^{1,\alpha}$ means
that the first derivatives are locally $\alpha$-H\"older continuous.
\end{definition}

Finite sums, positive scalar multiples, and fixed rescalings of the
argument of Dini moduli are again Dini moduli, after restricting the
interval if necessary. In particular $C^{1,\alpha}$ boundary, with
$0<\alpha\le1$, is $C^{1,\mathrm{Dini}}$.

\section{Elementary estimates for convex domains}

\begin{lemma}\label{lem:metric}
Let $\Omega\subset\C^n$ be convex.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $z+\zeta v\in\Omega$ for $|\zeta|<r$, then
$\kappa_\Omega(z;v)\le1/r$.
\item For $z\in\Omega$,
$\kappa_\Omega(z;v)\le\norm v/\delta_\Omega(z)$.
\item For fixed $z$, the function $\kappa_\Omega(z;\cdot)$ is
positively homogeneous and subadditive.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), insert the discs $\zeta\mapsto z+sv\zeta$,
$0<s<r$, in the defining infimum and let $s\uparrow r$.
The Euclidean ball $B(z,\delta_\Omega(z))$ is contained in $\Omega$;
applying (i) to its complex line sections proves (ii).
Homogeneity follows by rescaling the derivative in the definition.
For subadditivity, choose $a_j>\kappa_\Omega(z;v_j)$ and discs
$f_j:\D\to\Omega$ with $f_j(0)=z$ and $f_j'(0)=v_j/a_j$,
$j=1,2$. Such discs exist: choose a parameter below $a_j$ in the
defining infimum and precompose its disc with a suitable dilation.
Convexity puts
\[
 f=\frac{a_1}{a_1+a_2}f_1+\frac{a_2}{a_1+a_2}f_2
\]
in $\mathcal O(\D,\Omega)$, and
$f'(0)=(v_1+v_2)/(a_1+a_2)$.
Consequently $\kappa_\Omega(z;v_1+v_2)\le a_1+a_2$.
Letting $a_j\downarrow\kappa_\Omega(z;v_j)$ proves the assertion.
\end{proof}

\begin{lemma}\label{lem:distances}
Let $\Omega\subset\C^n$ be bounded and convex. Then
\begin{equation}\label{eq:distance-lower}
 k_\Omega(z,w)\ge\frac12
 \left|\log\frac{\delta_\Omega(z)}{\delta_\Omega(w)}\right|
 \qquad(z,w\in\Omega).
\end{equation}
For each $o\in\Omega$, there are $A,B>0$ and $r_*>0$ such that
\begin{equation}\label{eq:distance-upper}
 k_\Omega(o,z)\le A+B\log\frac1{\delta_\Omega(z)}
 \qquad(0<\delta_\Omega(z)<r_*).
\end{equation}
\end{lemma}
\begin{proof}
Assume $\delta_\Omega(z)\le\delta_\Omega(w)$ and take a nearest boundary
point $p$ to $z$. A supporting hyperplane at $p$ also supports the ball
$B(z,\delta_\Omega(z))\subset\Omega$. Its outward unit normal is
therefore $\nu=(p-z)/\delta_\Omega(z)$. This assertion does not require
boundary regularity: the minimum of the distance from $z$ to a plane
through $p$ is at most $\norm{p-z}$, and containing the open ball on
one side forces equality and perpendicularity.
The holomorphic affine map
\[
 L(\xi)=\ip{p-\xi}{\nu}
\]
takes $\Omega$ into $\mathbb H$, with
$L(z)=\delta_\Omega(z)$. The ball at $w$ lies in the same supporting
half-space, so
$\operatorname{Re}L(w)\ge\delta_\Omega(w)$.
The first formula in \eqref{eq:halfplane}, integrated along any curve,
gives
\[
 k_{\mathbb H}(a,b)\ge\frac12
 \left|\log\frac{\operatorname{Re}a}{\operatorname{Re}b}\right|.
\]
Indeed its infinitesimal length dominates
$\frac12|d\log\operatorname{Re}\zeta|$.
Holomorphic contraction proves \eqref{eq:distance-lower}.
Interchange $z,w$ when their boundary distances have the opposite order.

For the upper bound, put $d=\delta_\Omega(o)$,
$\delta=\delta_\Omega(z)$ and $D=\diam\Omega$. Convex combinations of
the balls at $o,z$ show that
\[
 \delta_\Omega((1-t)o+tz)\ge(1-t)d+t\delta.
\]
For example, apply convexity first to balls of slightly smaller radii
and then let those radii increase to $d,\delta$.
Lemma~\ref{lem:metric}(ii) and integration along the segment yield,
when $\delta<d/2$,
\[
 k_\Omega(o,z)
 \le D\int_0^1\frac{dt}{(1-t)d+t\delta}
 =\frac{D}{d-\delta}\log\frac d\delta
 \le\frac{2D}{d}\log\frac d\delta.
\]
Restricting $\delta<\min\{d/2,1\}$ and increasing the additive constant
proves \eqref{eq:distance-upper}.
\end{proof}

\begin{lemma}\label{lem:gap-distance}
If $F:\R^{m-1}\to\R$ is $L$-Lipschitz and
$D_F=\{(\xi,u):u>F(\xi)\}$, then
\[
 \frac{u-F(\xi)}{\sqrt{1+L^2}}
 \le\delta_{D_F}(\xi,u)\le u-F(\xi).
\]
\end{lemma}
\begin{proof}
The boundary point $(\xi,F(\xi))$ gives the upper estimate.
For $(\eta,s)\notin D_F$, we have $s\le F(\eta)$, whence
\[
 u-F(\xi)\le|u-s|+L\norm{\xi-\eta}
 \le\sqrt{1+L^2}\norm{(\xi,u)-(\eta,s)}.
\]
Taking the infimum over the complement proves the lower estimate.
\end{proof}

\section{Uniform first-order boundary geometry}

Throughout this section $\Omega$ is bounded and convex, with $C^1$
boundary. The outward unit normal is denoted by $N$.

\begin{lemma}\label{lem:normal-dini}
If $\partial\Omega$ is $C^{1,\mathrm{Dini}}$, then there is a
nondecreasing function $\omega:[0,\infty)\to[0,2]$ such that
\begin{equation}\label{eq:normal-modulus}
 \norm{N(p)-N(q)}\le\omega(\norm{p-q}),\qquad
 \lim_{r\downarrow0}\omega(r)=0,\qquad
 \int_0^{r_0}\frac{\omega(r)}r\,dr<\infty
\end{equation}
for some $r_0>0$. One may take
\[
 \omega(r)=\sup\{\norm{N(p)-N(q)}:
                 p,q\in\partial\Omega,\ \norm{p-q}\le r\}.
\]
\end{lemma}
\begin{proof}
In real graph coordinates $\partial\Omega=\{(X,f_i(X))\}$,
with the outward orientation chosen consistently, the normal is
\[
 \frac{(-Df_i(X),1)}{\sqrt{1+\norm{Df_i(X)}^2}}.
\]
On a smaller chart $Df_i$ is bounded. The displayed function of $Df_i$
is Lipschitz on that bounded range, so differences of normals are
bounded by a constant times a Dini modulus of $Df_i$. Orthogonal
projection onto the graph's base is $1$-Lipschitz; hence the difference
of the base coordinates is at most the ambient distance of the two
boundary points.

Choose finitely many smaller chart neighborhoods covering the compact
boundary, each with its closure contained in a chart on which such an
estimate holds. The Lebesgue number property of this finite cover
provides $r_0>0$ such that any two boundary points of distance less than
$r_0$ lie together in one of these chart neighborhoods. Thus, for
$r<r_0$, the actual uniform modulus in the statement is bounded by a
finite sum of constant multiples of Dini moduli. Its Dini integral is
finite. It is nondecreasing and bounded by $2$, and it tends to zero
by uniform continuity of $N$ on the compact boundary.
\end{proof}

\begin{lemma}\label{lem:tangent-graphs}
There is a uniform $r_1>0$ such that, for each $q\in\partial\Omega$,
there is a $C^1$ function $g_q$ on
$\{X\in T_q^{\R}\partial\Omega:\norm X<r_1\}$ with
\[
 q+X+g_q(X)N(q)\in\partial\Omega,\qquad
 g_q(0)=0,\quad Dg_q(0)=0,\quad \norm{Dg_q}\le1.
\]
If $\omega$ is the uniform modulus of the normal, then
\begin{equation}\label{eq:graph-remainder}
 \norm{Dg_q(X)}\le2\omega(2\norm X),\qquad
 |g_q(X)|\le2\norm X\,\omega(2\norm X).
\end{equation}
\end{lemma}
\begin{proof}
We first justify the uniform graph radius without differentiating $N$.
Take finitely many $C^1$ local defining functions $\rho_i$, with
$\Omega=\{\rho_i<0\}$ in their neighborhoods, and smaller compact
boundary patches covering $\partial\Omega$. On slightly larger
compact neighborhoods of these patches the gradients are uniformly
continuous and nonzero. Let $c>0$ be a common lower bound for their
norms at the boundary patches. At $q$ in the $i$th patch,
\[
 \nabla\rho_i(q)=\norm{\nabla\rho_i(q)}N(q).
\]
Choose a uniform small ambient radius so that all the points used below
remain in the defining-function neighborhoods and
$\norm{\nabla\rho_i(\xi)-\nabla\rho_i(q)}<c/8$ there.
For $X\perp N(q)$ and nearby $s$ this gives
\[
 \frac{\partial}{\partial s}\rho_i(q+X+sN(q))\ge7c/8,
 \qquad
 \norm{\Pi_q\nabla\rho_i(q+X+sN(q))}\le c/8,
\]
where $\Pi_q$ is real orthogonal projection onto $T_q^\R\partial\Omega$.
Also $|\rho_i(q+X)|\le(c/8)\norm X$, by integrating along the
tangential segment from $q$.

For $X\ne0$, evaluation at $s=\pm\norm X/2$ therefore gives opposite
strict signs. Strict monotonicity in $s$ yields a unique zero between
these values. For $X=0$ the zero is $s=0$. The implicit function theorem
gives a $C^1$ zero function $s=g_q(X)$, and its derivative has norm at
most $(c/8)/(7c/8)=1/7$. A fixed sufficiently small radius $r_1$ for
$X$ works for all the finitely many patches and all their points $q$.
This proves the claimed uniform graph representation, including the
weaker bound $\norm{Dg_q}\le1$.

Let $b=q+X+g_q(X)N(q)$. Since $g_q(0)=0$ and $\norm{Dg_q}\le1$,
$\norm{b-q}\le2\norm X$. The outward graph normal satisfies
\[
 N(b)=\frac{N(q)-Dg_q(X)}{\sqrt{1+\norm{Dg_q(X)}^2}},
 \qquad
 Dg_q(X)=-\frac{\Pi_qN(b)}{N(b)\cdot N(q)}.
\]
Here the gradient of $g_q$ is regarded as a tangent vector.
The denominator is at least $1/\sqrt2$, and
$\norm{\Pi_qN(b)}\le\norm{N(b)-N(q)}$.
This proves the first estimate in \eqref{eq:graph-remainder}.
Finally,
\[
 |g_q(X)|=\left|\int_0^1 Dg_q(tX)\cdot X\,dt\right|
 \le2\norm X\,\omega(2\norm X),
\]
using monotonicity of $\omega$.
\end{proof}

For $p,q\in\partial\Omega$, define the real supporting-plane gap
\[
 h(p,q)=(p-q)\cdot N(p)\ge0.
\]
The inequality is a consequence of convexity.

\begin{lemma}\label{lem:gap-normal}
There are $h_0>0$ and $C>0$ such that, whenever $h(p,q)<h_0$,
\begin{equation}\label{eq:gap-normal}
 \norm{N(p)-N(q)}
 \le C\left(\frac{h(p,q)}s+\omega(2s)\right)
 \qquad(0<s<r_1).
\end{equation}
The points $p,q$ need not be close in Euclidean distance.
\end{lemma}
\begin{proof}
If $h(p,q)=0$, the real supporting hyperplane at $p$ also supports
$\Omega$ at $q$. At a $C^1$ boundary point the outward unit supporting
normal is unique: a supporting normal annihilates every boundary
tangent vector (differentiate boundary curves in both directions), and
its orientation is fixed by the interior side. Thus
\begin{equation}\label{eq:zero-gap}
 h(p,q)=0\ \Longrightarrow\ N(p)=N(q).
\end{equation}
It follows by compactness that $h_0$ may be chosen so that
$h(p,q)<h_0$ implies $N(p)\cdot N(q)\ge0$.
Otherwise a sequence of pairs with gaps tending to zero and negative
normal scalar products would have a convergent subsequence violating
\eqref{eq:zero-gap}.

Decompose $N(p)=aN(q)+v$, with $v\perp N(q)$. We have $a\ge0$.
If $v=0$, unit length forces $a=1$ and the result follows.
Otherwise take $e=v/\norm v$ and apply the supporting inequality at $p$
to the boundary point $b=q+se+g_q(se)N(q)$ from
Lemma~\ref{lem:tangent-graphs}. It gives
\[
 s\norm v+a g_q(se)\le h(p,q).
\]
Since $|a|\le1$, \eqref{eq:graph-remainder} implies
\[
 \norm v\le h(p,q)/s+2\omega(2s).
\]
Furthermore,
\[
 \norm{N(p)-N(q)}^2=2(1-a)
 =\frac{2\norm v^2}{1+a}\le2\norm v^2.
\]
Combining these inequalities proves \eqref{eq:gap-normal}.
\end{proof}

\section{Finite increments of the complex supporting hyperplanes}

Assume now that $\partial\Omega$ is $C^{1,\mathrm{Dini}}$ and fix
$\omega$ as in Lemma~\ref{lem:normal-dini}. Define
\begin{equation}\label{eq:A-map}
 \A(p)=\bigl(N(p),\ip p{N(p)}\bigr)\in\C^n\times\C,
 \qquad p\in\partial\Omega.
\end{equation}
The product space has its Euclidean norm. This is a continuous map.

\begin{lemma}\label{lem:A-injective}
If $\Omega$ is $\C$-strictly convex, then $\A$ is injective.
\end{lemma}
\begin{proof}
If $\A(p)=\A(q)$, then $N(p)=N(q)$ and
$\ip{p-q}{N(p)}=0$. Thus $q\in H_p\cap\overline\Omega$.
Equation \eqref{eq:strict-face} gives $p=q$.
\end{proof}

For sufficiently small $r\ge0$, put
\begin{equation}\label{eq:eta}
 \eta(0)=0,\qquad \eta(r)=\sqrt r+\omega(2\sqrt r)\quad(r>0).
\end{equation}
This function is nondecreasing and tends to zero at zero. Moreover,
\begin{equation}\label{eq:eta-integral}
 \int_0^\varepsilon\frac{\eta(r)}r\,dr
 =2\sqrt\varepsilon+
  2\int_0^{2\sqrt\varepsilon}\frac{\omega(u)}u\,du<\infty
\end{equation}
when $\varepsilon$ is sufficiently small.

\begin{lemma}\label{lem:finite-increment}
For each $R>0$ there are $C_R,r_R>0$ such that the following holds.
If $z,w\in\Omega$, $k_\Omega(z,w)\le R$, and
$d:=\delta_\Omega(z)<r_R$, then, for any nearest boundary points
$p$ to $z$ and $q$ to $w$,
\begin{equation}\label{eq:A-increment}
 \norm{\A(p)-\A(q)}\le C_R\eta(d).
\end{equation}
\end{lemma}
\begin{proof}
Minimizing distance over the $C^1$ boundary shows that the minimizing
segments are normal: their scalar products with all boundary tangent
vectors vanish. The supporting inequality fixes their orientation.
Thus, with $d_w=\delta_\Omega(w)$,
\[
 z=p-dN(p),\qquad w=q-d_wN(q).
\]
No uniqueness of either nearest point is asserted or needed.

The holomorphic affine map
$L_p(\xi)=\ip{p-\xi}{N(p)}$ sends $\Omega$ into $\mathbb H$ and
satisfies $L_p(z)=d$. By contraction and \eqref{eq:halfplane},
\[
 \left|\frac{L_p(w)-d}{L_p(w)+d}\right|\le\tanh R=:t_R.
\]
The triangle inequality yields
\[
 |L_p(w)-d|\le t_R\bigl(|L_p(w)-d|+2d\bigr),
\]
so
\begin{equation}\label{eq:halfplane-ball}
 |L_p(w)-d|\le(e^{2R}-1)d,\qquad |L_p(w)|\le e^{2R}d.
\end{equation}
Because $B(w,d_w)$ lies in the supporting half-space,
\begin{equation}\label{eq:dw-control}
 d_w\le\operatorname{Re}L_p(w)\le e^{2R}d.
\end{equation}
For the first inequality, take $0<a<d_w$ and use
$w+aN(p)\in\Omega$, which gives
$\operatorname{Re}L_p(w)-a>0$, and then let $a\uparrow d_w$.

We also have
\[
 L_p(w)=\ip{p-q}{N(p)}+d_w\ip{N(q)}{N(p)}.
\]
Equations \eqref{eq:halfplane-ball}--\eqref{eq:dw-control} imply
\begin{equation}\label{eq:complex-gap}
 \left|\ip{p-q}{N(p)}\right|\le2e^{2R}d.
\end{equation}
Consequently $0\le h(p,q)\le2e^{2R}d$.
Choose $r_R$ small enough that this gap is less than $h_0$ and
$\sqrt d<r_1$. Lemma~\ref{lem:gap-normal}, with $s=\sqrt d$, gives
\begin{equation}\label{eq:normal-increment}
 \norm{N(p)-N(q)}\le C_R\bigl(\sqrt d+\omega(2\sqrt d)\bigr).
\end{equation}
Finally,
\[
 \left|\ip q{N(q)}-\ip p{N(p)}\right|
 \le\left|\ip{q-p}{N(p)}\right|
       +\norm q\,\norm{N(q)-N(p)}.
\]
The boundary is bounded; for $d<1$, $d\le\sqrt d$.
Combining this observation with
\eqref{eq:complex-gap}--\eqref{eq:normal-increment} proves the lemma.
\end{proof}

\begin{remark}\label{rem:holder-increment}
If $\partial\Omega$ is $C^{1,\alpha}$, then
$\omega(s)\le C s^\alpha$ for small $s$. The same proof, using
$s=d^{1/(1+\alpha)}$ in Lemma~\ref{lem:gap-normal}, gives
\begin{equation}\label{eq:holder-increment}
 \norm{\A(p)-\A(q)}\le C_R d^{\alpha/(1+\alpha)}
 \qquad\text{when }k_\Omega(z,w)\le R.
\end{equation}
Indeed both $d/s$ and $s^\alpha$ equal
$d^{\alpha/(1+\alpha)}$, and the term $d$ in
\eqref{eq:complex-gap} is bounded by the same power for $d<1$.
\end{remark}

\section{Dini summation and full visibility}

The next proposition records the complete estimate along escaping
almost-geodesics. It will also identify precisely where strict convexity
is used.

\begin{proposition}\label{prop:oscillation}
Let $\Omega$ be bounded and convex with $C^{1,\mathrm{Dini}}$ boundary.
Fix $\lambda\ge1$ and $\epsilon\ge0$. Suppose
$\sigma_j:[a_j,b_j]\to\Omega$ are
$(\lambda,\epsilon)$-almost-geodesics and
\[
 M_j:=\max_{[a_j,b_j]}\delta_\Omega(\sigma_j(t))\longrightarrow0.
\]
For each $t$, choose any nearest point $\pi_j(t)\in\partial\Omega$ to
$\sigma_j(t)$. Then
\begin{equation}\label{eq:A-oscillation}
 \sup_{s,t\in[a_j,b_j]}
 \norm{\A(\pi_j(s))-\A(\pi_j(t))}\longrightarrow0.
\end{equation}
No regularity of the selections $\pi_j$ is required.
\end{proposition}
\begin{proof}
The curves are continuous, so their maximum boundary distance is
attained. Translate the parameter intervals so that $0\in[a_j,b_j]$
and $\delta_\Omega(\sigma_j(0))=M_j$.
Fix $o\in\Omega$, and let $A,B$ be as in
Lemma~\ref{lem:distances}. For large $j$ all the curve points lie in
the range of \eqref{eq:distance-upper}. Since their boundary distances
are at most $M_j$, the almost-geodesic lower bound gives
\begin{align*}
 \frac{|t|}{\lambda}-\epsilon
 &\le k_\Omega(\sigma_j(0),\sigma_j(t))\\
 &\le 2A+B\log(1/M_j)
            +B\log(1/\delta_\Omega(\sigma_j(t)))\\
 &\le2A+2B\log(1/\delta_\Omega(\sigma_j(t))).
\end{align*}
Consequently, with constants
$A_0=\exp((2A+\epsilon)/(2B))$ and $c=1/(2B\lambda)$,
\begin{equation}\label{eq:envelope}
 \delta_\Omega(\sigma_j(t))
 \le\min\{M_j,A_0e^{-c|t|}\}.
\end{equation}

Set $R=\lambda+\epsilon$. A parameter step of length at most one has
Kobayashi distance at most $R$, by the almost-geodesic upper bound.
Choose a fixed $r_*>0$ so small that
$r_*\le r_R$, \eqref{eq:eta-integral} holds up to $r_*$,
and the finite-increment lemma applies whenever the first point has
boundary distance at most $r_*$. Discard finitely many $j$ so that
$M_j<r_*$.

For $t\ge0$, partition $[0,t]$ at the integers and at $t$; if $t$ is an
integer, no additional last step is needed. Apply
Lemma~\ref{lem:finite-increment} to each successive pair, using the same
chosen nearest point at each shared vertex. Telescoping and
\eqref{eq:envelope} give
\[
 \norm{\A(\pi_j(t))-\A(\pi_j(0))}
 \le C_R\sum_{m=0}^\infty
       \eta\bigl(\min\{M_j,A_0e^{-cm}\}\bigr).
\]
For $t\le0$, partition from $0$ towards $t$ at $0,-1,-2,\ldots$ and
the endpoint. Use the vertex closer to $0$ as the first point in each
application of the finite-increment lemma. The identical estimate
follows. It is valid for arbitrary nearest-point choices, so a single
choice at each curve point suffices throughout.

The series tends to zero as $j\to\infty$. To prove this without an
unjustified exchange of limits, dominate its $m$th term by
\[
 u_m=\eta\bigl(\min\{r_*,A_0e^{-cm}\}\bigr).
\]
For sufficiently large $m$, both $A_0e^{-cm}$ and
$A_0e^{-c(m-1)}$ lie below $r_*$. Monotonicity gives
\[
 \eta(A_0e^{-cm})\le\frac1c
 \int_{A_0e^{-cm}}^{A_0e^{-c(m-1)}}\frac{\eta(r)}r\,dr.
\]
The intervals of integration have disjoint interiors, so
\eqref{eq:eta-integral} proves $\sum_m u_m<\infty$.
For fixed $m$, the original term tends to zero because $M_j\to0$ and
$\eta(r)\to0$. Dominated convergence for the counting measure on the
nonnegative integers therefore shows that the displayed series tends
to zero. The triangle inequality, through the point at time $0$,
proves \eqref{eq:A-oscillation}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
If full visibility fails, there are fixed $\lambda\ge1$, $\epsilon\ge0$
and distinct $p,q\in\partial\Omega$ for which no pair of neighborhoods
and compact set in Definition~\ref{def:visibility} works.
Take shrinking balls about $p,q$ with disjoint closures and the compact
sets
\[
 K_j=\{z\in\Omega:\delta_\Omega(z)\ge1/j\}.
\]
These sets are compact because $\Omega$ is bounded and their points
stay a positive distance from its complement. Failure of visibility
provides corresponding almost-geodesics with endpoints tending to
$p,q$ and avoiding $K_j$. Their maximum boundary distances tend to
zero.

Choose nearest boundary points at their endpoints. These nearest points
also tend to $p,q$, respectively: their distances to the corresponding
curve endpoints are the boundary distances, which tend to zero.
Proposition~\ref{prop:oscillation} and continuity of $\A$ give
$\A(p)=\A(q)$. Lemma~\ref{lem:A-injective} forces $p=q$, a contradiction.
The constants $\lambda,\epsilon$ were arbitrary fixed constants; hence
the conclusion is full visibility.
\end{proof}

\begin{corollary}\label{cor:holder}
Every bounded convex, $\C$-strictly convex domain with $C^{1,\alpha}$
boundary, $0<\alpha\le1$, has full visibility. In particular, $C^2$
boundary suffices; no modulus hypothesis on second derivatives is needed.
\end{corollary}
\begin{proof}
The first assertion follows from
$\int_0^{r_0}r^\alpha\,dr/r<\infty$ and
Theorem~\ref{thm:A}. On smaller compact $C^2$ charts the second
derivatives are bounded, so the first derivatives are Lipschitz.
Thus a compact $C^2$ boundary is $C^{1,1}$, which is covered by the
first assertion.
\end{proof}

\begin{corollary}\label{cor:cluster-face}
In Proposition~\ref{prop:oscillation}, suppose the initial endpoints
converge to $p\in\partial\Omega$. Every boundary cluster point of the
curve images belongs to $H_p\cap\partial\Omega$ and has outward normal
$N(p)$. This assertion does not require $\C$-strict convexity.
\end{corollary}
\begin{proof}
If $\sigma_{j_k}(t_k)\to q$, then $\delta_\Omega(\sigma_{j_k}(t_k))\to0$
makes any corresponding nearest points converge to $q$.
Nearest points to the initial endpoints converge to $p$.
Equation \eqref{eq:A-oscillation} gives $\A(q)=\A(p)$.
By the definition of $\A$, $N(q)=N(p)$ and
$\ip{q-p}{N(p)}=0$, which is the claimed conclusion.
\end{proof}

\begin{remark}
The complex coordinate in \eqref{eq:A-map} is essential: a real supporting
face can contain more than one point even when a domain is
$\C$-strictly convex. The half-plane projection controls the complex
quantity in \eqref{eq:complex-gap}, and therefore controls the affine
complex hyperplane, not only its real supporting normal.
The proof uses no differentiability of the normal or of a nearest-point
projection. In fact the summation step uses only the two distance
inequalities for almost-geodesics, not their infinitesimal speed bound.
\end{remark}

\end{document}